\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A conjectured classification of IDP reflexive weighted projective space simplices is false}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\simp}[1]{\Delta_{(1,#1)}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\below}{\preccurlyeq}
\newcommand{\file}[1]{\texttt{#1}}

\title[IDP reflexive weighted projective space simplices]{A conjectured classification of IDP reflexive weighted projective space simplices is false}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{52B20, 11A05, 06A07}
\keywords{reflexive simplex, integer decomposition property, weighted projective space, divisibility, lattice polytope}

\begin{document}

\begin{abstract}
For a vector $q$ of positive integers let $\Delta_{(1,q)}$ be the convex hull of the standard basis vectors and $-q$. Let
$r_1<\dots<r_d$ be the distinct entries of $q$, and let $x_i$ be the number of times that $r_i$ occurs. For $d\le3$ it is
known that for all multiplicities $x_1,\dots,x_d$ and all possible divisibility relations between the $r_i$ there is exactly
one reflexive simplex $\Delta_{(1,q)}$ with the integer decomposition property (IDP). Braun, Davis, Hanely, Lane and Solus
conjectured that this is so for every $d$, as long as there is at least one relation. Both halves of the conjecture are
false. We show that existence fails for every $d\ge5$: for the multiplicities $(1,1,1,1,2)$ there are two sets of relations
that no IDP reflexive simplex has. That uniqueness fails was known before, from public notes of September and December 2026.
We add data for every $d\ge4$ that belong to exactly two IDP reflexive simplices. For $d=4$ these are the simplices of
$(3,6,20,30)$ and $(3,12,32,48)$. All proofs can be checked by hand. We ask whether there is at most one simplex if
$x_i\ge2$ for all $i\ge4$. A computation shows that this is true for $d=4$ and $x_i\le4$ and for $d=5$ and $x_i\le3$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The simplices}

Let $q=(q_1,\dots,q_n)$ be a vector of positive integers with $q_1\le\dots\le q_n$, and let
\[
  \simp q=\operatorname{conv}\{e_1,\dots,e_n,-q\}\subset\RR^n,
\]
where $e_1,\dots,e_n$ is the standard basis. These simplices are called \emph{weighted projective space simplices} in
\cite{BDHLS}. They belong to weighted projective spaces with the weights $1,q_1,\dots,q_n$, see \cite{Conrads}. We are
interested in two properties of a lattice polytope $P\subset\RR^n$. It has the \emph{integer decomposition property}, or is
\emph{IDP}, if for every integer $m\ge1$ every lattice point of $mP$ is a sum of $m$ lattice points of $P$. It is
\emph{reflexive} if, possibly after a translation by an integer vector, the origin is an interior point of $P$ and the
polar dual of $P$ is a lattice polytope as well. By a theorem of Conrads (\cite{Conrads}, see \cite[Theorem 1]{BDHLS})
the simplex $\simp q$ is reflexive if and only if
\begin{equation}\label{eq:conrads}
  q_i\ \text{ divides }\ 1+q_1+\dots+q_n\qquad\text{for all }i.
\end{equation}
This is easy to see. The origin is an interior point of $\simp q$, and a reflexive polytope has only one interior lattice
point. If $N$ is the number on the right, the polar dual of $\simp q$ has the vertices $(1,\dots,1)$ and
$(1,\dots,1)-(N/q_i)e_i$ for $1\le i\le n$.

In general it is hard to decide whether a polytope is IDP. For the reasons why one wants to know this for reflexive polytopes,
among them questions about unimodal $h^*$-polynomials, we refer to the introduction of \cite{BDHLS}.

\subsection{The conjecture}

Let $r_1<\dots<r_d$ be the distinct entries of $q$, and let $x_i$ be the number of times that $r_i$ occurs, so
$q=(r_1^{x_1},\dots,r_d^{x_d})$. The vector $r=(r_1,\dots,r_d)$ is the \emph{support vector} of $q$, and
$x=(x_1,\dots,x_d)$ is its \emph{multiplicity vector}. The divisibility relations between the entries define a partial order
$\Omega$ on $\{1,\dots,d\}$: for $i\ne j$ let
\[
  i<_\Omega j\quad\text{if and only if}\quad r_i\text{ divides }r_j .
\]
In \cite{BDHLS} the vector $r$ is then called \emph{division compatible} with $\Omega$. We call $\Omega$ the \emph{poset
of} $q$. It is \emph{naturally labeled}, which means that $i<_\Omega j$ implies $i<j$. Conversely, every naturally labeled
poset $\Omega$ on $\{1,\dots,d\}$ is the poset of some vector. To see this, choose primes $p_1,\dots,p_d$ such that each of
them is larger than the product of the ones before it, and let $r_j$ be the product of $p_j$ and of all $p_i$ with
$i<_\Omega j$.

\begin{conjecture}[Braun, Davis, Hanely, Lane and Solus {\cite[Conjecture 1]{BDHLS}}]\label{conj:main}
Let $x$ be a vector of $d$ positive integers, and let $\Omega$ be a naturally labeled poset on $\{1,\dots,d\}$ that is
not an antichain. Then there is a unique IDP reflexive simplex $\simp q$ with multiplicity vector $x$ and poset $\Omega$.
\end{conjecture}

This extends what is known for $d\le3$. For $d=1$ the simplex is IDP and reflexive if and only if $q=(1,\dots,1)$
\cite[Theorem 3.2]{BDS}. For $d=2$ there are exactly two such simplices for every $x$ (\cite[Theorem 4.1]{BDS}, see \cite[Theorem 8]{BDHLS}),
those of
\[
  q=\bigl(1^{x_1},(1+x_1)^{x_2}\bigr)\qquad\text{and}\qquad
  q=\bigl((1+x_2)^{x_1},(1+x_1(1+x_2))^{x_2}\bigr).
\]
In the first one $r_1$ divides $r_2$, in the second one it does not. For $d=3$ the main theorem of \cite{BDHLS} gives
seven support vectors for every $x$, one for each of the seven naturally labeled posets on $\{1,2,3\}$
\cite[Theorem 9]{BDHLS}. So for $d\le3$ the statement of the conjecture is true, also for antichains. Nothing in the
present paper affects these results.

The versions of \cite{BDHLS} differ in what they say about larger $d$. The first arXiv version, of March 2021, has no
conjecture. It says that it would be of interest to know whether, as for $d\le3$, there is always at most one simplex for
given $x$ and $\Omega$. The second one, of November 2022, has the conjecture for all naturally labeled posets (Conjecture 3.5
there). The journal version leaves out the antichains. None of the posets below is an antichain. So the following two
theorems answer the question of the first version in the negative, and they refute the conjecture in both forms.

That uniqueness fails was known before. A comment of 18 September 2026 in the GitHub project trureturing \cite{Tru} lists the
conjecture as refuted, with the poset and the two vectors of Theorem~\ref{thm:unique}(a) below, but without a proof. The first
published proof that we know of appeared on 1 December 2026 in the collection solved-conjectures \cite{For}, together with a
formalization in Lean. There the simplices of $(2,9,24,36)$, $(5,9,30,45)$ and $(4,15,40,60)$ are shown to be IDP and
reflexive, and all three have the same poset, with the relations $1<3$, $1<4$, $2<4$. The same source has two extensions. With
this poset uniqueness fails for all multiplicity vectors $(a,1,1,1)$ with $a\ge1$, which gives examples in every dimension
$n\ge4$, and a new largest entry can be added to an example, as in Proposition~\ref{prop:top} below. Neither of the two
sources treats existence. We learned of them only after a computer search had led us to our examples. What we add on
uniqueness are posets that belong to exactly two simplices (Theorem~\ref{thm:unique}) and the question what remains true for
larger multiplicities (Section~\ref{sec:left}).

\subsection{Results}

\begin{theorem}[Data with exactly two simplices]\label{thm:unique}
\begin{enumerate}
\item[\textup{(a)}] Let $\Omega$ be the poset on $\{1,2,3,4\}$ with the relations $1<2$, $1<4$, $2<4$. There are exactly two IDP
reflexive simplices $\simp q$ with multiplicity vector $(1,1,1,1)$ and poset $\Omega$, namely those of
\[
  q=(3,6,20,30)\qquad\text{and}\qquad q=(3,12,32,48).
\]
\item[\textup{(b)}] For all $d\ge4$ and all positive integers $x_5,\dots,x_d$ there is a naturally labeled poset on
$\{1,\dots,d\}$ that is not an antichain and that belongs to exactly two IDP reflexive simplices with multiplicity
vector $(1,1,1,1,x_5,\dots,x_d)$.
\end{enumerate}
\end{theorem}

For example, $(3,6,20,30,60,60)$ and $(3,12,32,48,96,96)$ have the same multiplicity vector $(1,1,1,1,2)$ and the same poset,
and both simplices are IDP and reflexive.

\begin{theorem}[Existence fails]\label{thm:exist}
Let $A$ and $B$ be the posets on $\{1,2,3,4,5\}$ with the relations
\[
  A:\ 1<3,\ 1<4,\ 2<3,\ 2<5;\qquad\qquad B:\ 1<3,\ 1<5,\ 2<3,\ 2<4 .
\]
\begin{enumerate}
\item[\textup{(a)}] There is no IDP reflexive simplex $\simp q$ with multiplicity vector $(1,1,1,1,2)$ and poset $A$ or $B$.
\item[\textup{(b)}] For all $d\ge5$ and all positive integers $x_6,\dots,x_d$ there is a naturally labeled poset on
$\{1,\dots,d\}$ that is not an antichain and that belongs to no IDP reflexive simplex with multiplicity
vector $(1,1,1,1,2,x_6,\dots,x_d)$.
\end{enumerate}
\end{theorem}

So Conjecture~\ref{conj:main} is false for every $d\ge4$, and for every $d\ge5$ both halves of it fail. The three posets are
shown in Figure~\ref{fig:posets}. The posets $A$ and $B$ differ only in their labels: if we exchange $1$ and $2$ in $A$, we get
$B$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95, every node/.style={circle, draw, inner sep=0pt, minimum size=5.5mm, font=\small}]
  \begin{scope}
    \node (a1) at (0,0) {1};
    \node (a2) at (0,1) {2};
    \node (a4) at (0,2) {4};
    \node (a3) at (1,0) {3};
    \draw (a1)--(a2)--(a4);
  \end{scope}
  \begin{scope}[xshift=3.6cm, yshift=0.45cm]
    \node (b1) at (0.6,0) {1};
    \node (b2) at (1.8,0) {2};
    \node (b4) at (0,1.1) {4};
    \node (b3) at (1.2,1.1) {3};
    \node (b5) at (2.4,1.1) {5};
    \draw (b4)--(b1)--(b3)--(b2)--(b5);
  \end{scope}
  \begin{scope}[xshift=8.6cm, yshift=0.45cm]
    \node (c1) at (0.6,0) {1};
    \node (c2) at (1.8,0) {2};
    \node (c5) at (0,1.1) {5};
    \node (c3) at (1.2,1.1) {3};
    \node (c4) at (2.4,1.1) {4};
    \draw (c5)--(c1)--(c3)--(c2)--(c4);
  \end{scope}
\end{tikzpicture}
\caption{The poset $\Omega$ of Theorem~\ref{thm:unique} (left) and the posets $A$ (middle) and $B$ (right) of
Theorem~\ref{thm:exist}. Smaller elements are drawn below larger ones.}
\label{fig:posets}
\end{figure}

Section~\ref{sec:points} describes the lattice points of $\simp q$ by remainders, as in \cite{BDS} and \cite{BDHLS}, and shows what
happens when a new largest entry is added that is a multiple of all others. Sections~\ref{sec:unique} and~\ref{sec:exist}
contain the proofs of the two theorems. They do not use a computer. In Section~\ref{sec:left} we report on a
computation for $d=4$ and $d=5$ and ask what is left of the conjecture. Section~\ref{sec:programs} describes the
programs.

\section{Lattice points and remainders}\label{sec:points}

In this section $\simp q$ is a reflexive simplex with support vector $r$, multiplicity vector $x$ and poset $\Omega$. We put
\begin{equation}\label{eq:N}
  N=1+\sum_{i=1}^dx_ir_i,\qquad S_i=\frac N{r_i}\quad(1\le i\le d).
\end{equation}
By \eqref{eq:conrads} the $S_i$ are integers, and $S_1>S_2>\dots>S_d\ge2$. They satisfy
\begin{equation}\label{eq:sum}
  \sum_{i=1}^d\frac{x_i}{S_i}+\frac1N=1,
\end{equation}
and for $i\ne j$ we have
\begin{equation}\label{eq:order}
  i<_\Omega j\quad\text{if and only if}\quad S_j\text{ divides }S_i .
\end{equation}
By $b\bmod S$ we mean the remainder in $\{0,1,\dots,S-1\}$. For integers $b\ge0$ let
\begin{equation}\label{eq:w}
  w(b)=b-\sum_{i=1}^dx_i\Bigl\lfloor\frac b{S_i}\Bigr\rfloor .
\end{equation}
For $b,c\in\{0,1,\dots,N-1\}$ we write $c\below b$, and say that $c$ is \emph{below} $b$, if
\[
  c\le b\qquad\text{and}\qquad c\bmod S_i\le b\bmod S_i\quad\text{for }i=1,\dots,d .
\]
For example, $w(1)=1$, and $1\below b$ if and only if none of the $S_i$ divides $b$.

\begin{lemma}\label{lem:points}
Let $\simp q$ be reflexive.
\begin{enumerate}
\item[\textup{(a)}] The simplex $\simp q$ is IDP if and only if for every $b\in\{1,\dots,N-1\}$ with $w(b)\ge2$ there is a
$c\below b$ with $w(c)=1$.
\item[\textup{(b)}] If $\simp q$ is IDP, then $w(S_j)=1$ for $j=1,\dots,d$. In other words,
\begin{equation}\label{eq:necessary}
  S_j-\sum_{i=j+1}^dx_i\Bigl\lfloor\frac{S_j}{S_i}\Bigr\rfloor=1+x_j\qquad(1\le j\le d).
\end{equation}
\end{enumerate}
\end{lemma}

Both parts are due to Braun, Davis and Solus, in a slightly different form. Part (a) is \cite[Theorem 2.3]{BDS}, where only
certain values of $b$ are considered. Part (b) is the necessary condition \cite[Corollary 2.4]{BDS}, which appears in
\cite[Corollary 1]{BDHLS} as $1+\sum_ix_i(r_i\bmod r_j)=r_j$. The function $w$ is in \cite[Theorem 2.2]{BDS}. We include the
proof because everything below rests on this lemma.

\begin{proof}
Let $v_0=(1,-q)$ and $v_j=(1,e_j)$ for $1\le j\le n$. These vectors are linearly independent. The lattice points of
$m\simp q$ correspond to the lattice points with first coordinate $m$ in the cone generated by $v_0,\dots,v_n$. We call the
first coordinate of a point its height. If we subtract from a lattice point of the cone suitable integer multiples of the $v_j$, we get a
lattice point of the set
\[
  \Pi=\Bigl\{\sum_{j=0}^n\lambda_jv_j:\ 0\le\lambda_j<1\Bigr\}.
\]
So every lattice point of the cone is a sum of some of the $v_j$, which have height $1$, and of one lattice point of $\Pi$.

We determine the lattice points of $\Pi$. If $\sum_j\lambda_jv_j$ is one of them, then $\lambda_j-\lambda_0q_j$ is an integer for
$1\le j\le n$, and the height $\lambda_0+\lambda_1+\dots+\lambda_n$ is an integer. So $\lambda_j$ is the fractional part of
$\lambda_0q_j$, and $\lambda_0N=\lambda_0+\sum_{j\ge1}\lambda_0q_j$ is an integer $b$ with $0\le b<N$. Conversely, let $b$ be such
an integer, and let $u(b)$ be the point with $\lambda_0=b/N$ for which $\lambda_j$ is the fractional part of $bq_j/N$. If
$q_j=r_i$, then $bq_j/N=b/S_i$, so
\begin{equation}\label{eq:lambda}
  \lambda_j=\frac{b\bmod S_i}{S_i} .
\end{equation}
The coordinate of $u(b)$ that belongs to $e_j$ is $-\fl{b/S_i}$, and the height is
\[
  \frac bN+\sum_{j=1}^n\Bigl(\frac{bq_j}N-\Bigl\lfloor\frac{bq_j}N\Bigr\rfloor\Bigr)=b-\sum_{i=1}^dx_i\Bigl\lfloor\frac b{S_i}\Bigr\rfloor=w(b).
\]
Hence the lattice points of $\Pi$ are $u(0)=0,u(1),\dots,u(N-1)$, and $u(b)$ has height $w(b)$. For $b\ge1$ the height is positive,
because $\lambda_0>0$.

Let $b,c\in\{0,\dots,N-1\}$. By \eqref{eq:lambda} the point $u(b)-u(c)$ is in the cone if and only if $c\below b$. In
this case it is in $\Pi$, and therefore $u(b)-u(c)=u(b-c)$ and $w(b-c)=w(b)-w(c)$. Now let $u(b)$ be a sum of lattice points
$p_1,\dots,p_m\ne0$ of the cone. The coefficients of $p_1,\dots,p_m$ with respect to $v_0,\dots,v_n$ add up to those of
$u(b)$. So each $p_k$ is in $\Pi$, and
\begin{equation}\label{eq:parts}
  p_k=u(c_k)\quad\text{with}\quad 1\le c_k\below b,\qquad\qquad c_1+\dots+c_m=b .
\end{equation}

(a) Assume that the condition holds. By induction on $w(b)$, every $u(b)$ with $b\ge1$ is a sum of $w(b)$ points
$u(c)$ with $w(c)=1$, so $\simp q$ is IDP. Conversely, if $\simp q$ is IDP and $w(b)\ge2$, then $u(b)$ is a sum of $w(b)$
lattice points of height $1$ in the cone. By \eqref{eq:parts} the first of them is $u(c)$ for some $c\below b$, and $w(c)=1$.

(b) Let $\simp q$ be IDP. If $r_j=1$, then $S_j=N$ and $w(N)=N-\sum_ix_ir_i=1$. Otherwise $S_j<N$, and $u(S_j)$ is a sum of
$w(S_j)$ points $u(c_k)$ as in \eqref{eq:parts}. Since $c_k\below S_j$ and $S_j\bmod S_j=0$, every $c_k$ is a positive multiple of
$S_j$. But the sum of the $c_k$ is $S_j$. So there is only one of them, and $w(S_j)=1$. This is \eqref{eq:necessary}, because
$\fl{S_j/S_i}$ is $0$ for $i<j$ and $1$ for $i=j$.
\end{proof}

For $j=d$ equation \eqref{eq:necessary} says that
\begin{equation}\label{eq:last}
  S_d=1+x_d .
\end{equation}

Now we add a new largest entry. For a poset $\Omega$ on $\{1,\dots,d\}$ let $\Omega^+$ be the poset on
$\{1,\dots,d+1\}$ that consists of $\Omega$ and of a new greatest element $d+1$.

\begin{proposition}\label{prop:top}
Let $\Omega$ be a naturally labeled poset on $\{1,\dots,d\}$, and let $x_1,\dots,x_d,y$ be positive integers. The map
\[
  p\ \mapsto\ (p,M^y),\qquad M=1+\sum_jp_j,
\]
is a bijection between the vectors $p$ with multiplicity vector $(x_1,\dots,x_d)$ and poset $\Omega$ for which $\simp p$ is IDP and
reflexive, and the vectors $q$ with multiplicity vector $(x_1,\dots,x_d,y)$ and poset $\Omega^+$ for which $\simp q$ is IDP and
reflexive.
\end{proposition}

Both directions are known, in the language of affine free sums. That $(p,M^y)$ inherits the two properties from $p$ is a
special case of a theorem of Braun and Davis (\cite[Corollary 2.7]{BD}, see also \cite[Theorem 3.4]{BDS}), and that every $q$
arises in this way is \cite[Proposition 3.6]{BDS}. We give a short proof with remainders.

\begin{proof}
Let $p$ be a vector with multiplicity vector $(x_1,\dots,x_d)$, support vector $(r_1,\dots,r_d)$ and poset $\Omega$ such that
$\simp p$ is reflexive. Put $q=(p,M^y)$ and $m=1+y$. Every $r_i$ is smaller than $M$ and divides $M$. So $q$ has the multiplicity
vector $(x_1,\dots,x_d,y)$ and the poset $\Omega^+$. Since $1+\sum_jq_j=M+yM=mM$, all entries of $q$ divide this number, and $\simp q$ is
reflexive. We show that $\simp q$ is IDP if and only if $\simp p$ is IDP.

Let $S_i=M/r_i$, and let $w$ be the function \eqref{eq:w} for $p$. For $q$ the numbers $S_1,\dots,S_d$ are replaced by
$mS_1,\dots,mS_d$, and there is one more, $mM/M=m$. Let $w^+$ be the function \eqref{eq:w} for $q$. We write the integers $b$ with
$0\le b<mM$ as $b=ma+t$ with $0\le a<M$ and $0\le t<m$. Then
\[
  \Bigl\lfloor\frac b{mS_i}\Bigr\rfloor=\Bigl\lfloor\frac a{S_i}\Bigr\rfloor,\qquad
  \Bigl\lfloor\frac bm\Bigr\rfloor=a,\qquad
  b\bmod mS_i=m(a\bmod S_i)+t,\qquad b\bmod m=t,
\]
and therefore
\begin{equation}\label{eq:lift}
  w^+(ma+t)=ma+t-\sum_{i=1}^dx_i\Bigl\lfloor\frac a{S_i}\Bigr\rfloor-(m-1)a=w(a)+t .
\end{equation}
Assume that $\simp p$ is IDP, and let $w^+(b)\ge2$. If $t\ge1$, then none of the numbers $mS_1,\dots,mS_d,m$ divides $b$, so
$1\below b$, and $w^+(1)=1$. If $t=0$, then $w(a)=w^+(b)\ge2$. So there is a $c\below a$ with $w(c)=1$, and we get $mc\below b$ and
$w^+(mc)=1$. By Lemma~\ref{lem:points}(a) $\simp q$ is IDP. Conversely, assume that $\simp q$ is IDP, and let $w(a)\ge2$. By
\eqref{eq:lift} we have $w^+(ma)\ge2$, so there is a $c'\below ma$ with $w^+(c')=1$. Since $ma\bmod m=0$, the number $c'$ is a multiple of
$m$, say $c'=mc$. Then $w(c)=1$ and $c\below a$. Hence $\simp p$ is IDP.

The map is injective, since $p$ is the beginning of $q$. It remains to show that every $q$ as in the proposition has the form
$(p,M^y)$. Let $(r_1,\dots,r_{d+1})$ be the support vector
of $q$, let $N=1+\sum_jq_j$, and let $p$ be the vector that we get from $q$ if we remove the $y$ entries $r_{d+1}$. By
\eqref{eq:last}, applied to $q$, we have $N=(1+y)r_{d+1}$. So $1+\sum_jp_j=N-yr_{d+1}=r_{d+1}$, and $q=(p,M^y)$ with
$M=r_{d+1}$. Since $d+1$ is the greatest element of $\Omega^+$, the numbers $r_1,\dots,r_d$ divide $M$, so $\simp p$ is
reflexive. The poset of $p$ is $\Omega$, and by the first part of the proof $\simp p$ is IDP.
\end{proof}

\section{Two simplices with the same data}\label{sec:unique}

\begin{proof}[Proof of Theorem~\ref{thm:unique}]
(a) First we look at the two given vectors. We have $3\mid6\mid30$ and $3\mid12\mid48$. The number $20$ is not a multiple of $3$ or $6$ and does
not divide $30$, and $32$ is not a multiple of $3$ or $12$ and does not divide $48$. So both vectors have the poset $\Omega$. The
sums are
\[
  1+3+6+20+30=60,\qquad 1+3+12+32+48=96 .
\]
Hence \eqref{eq:conrads} holds, and both simplices are reflexive. The numbers in \eqref{eq:N} are
\begin{align*}
  q=(3,6,20,30):&\qquad N=60,\quad (S_1,S_2,S_3,S_4)=(20,10,3,2),\\
  q=(3,12,32,48):&\qquad N=96,\quad (S_1,S_2,S_3,S_4)=(32,8,3,2).
\end{align*}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
$c$ & remainders of $c$ & numbers $b$\\
\midrule
\multicolumn{3}{l}{$q=(3,6,20,30)$, remainders modulo $20$, $10$, $3$, $2$}\\[2pt]
\multicolumn{2}{l}{$w(b)=1$} & 2, 3, 4, 6, 10, 12, 20, 21, 22, 24, 40, 42\\
3 & 3, 3, 0, 1 & 9, 15, 27, 45\\
4 & 4, 4, 1, 0 & 8, 14, 16, 26, 28, 44, 46\\
6 & 6, 6, 0, 0 & 18, 48\\
\midrule
\multicolumn{3}{l}{$q=(3,12,32,48)$, remainders modulo $32$, $8$, $3$, $2$}\\[2pt]
\multicolumn{2}{l}{$w(b)=1$} & 2, 3, 4, 6, 8, 9, 10, 12, 16, 18, 24, 32, 33, 34, 36, 40, 42, 64, 66, 72\\
2 & 2, 2, 2, 0 & 26, 74\\
3 & 3, 3, 0, 1 & 15, 21, 27, 39, 45, 69, 75\\
4 & 4, 4, 1, 0 & 14, 20, 22, 28, 38, 44, 46, 68, 70, 76\\
6 & 6, 6, 0, 0 & 30, 78\\
\bottomrule
\end{tabular}
\caption{The numbers $b$ that are divisible by $2$ or $3$ and are not in one of the intervals of step~2. In the rows with a number
$c$ we have $w(c)=1$ and $c\below b$.}
\label{tab:idp}
\end{table}

We show that both simplices are IDP. By Lemma~\ref{lem:points}(a) it is enough to find for every $b\in\{1,\dots,N-1\}$ with
$w(b)\ne1$ a $c\below b$ with $w(c)=1$.
\begin{enumerate}
\item[1.] Let $b$ be divisible neither by $2$ nor by $3$. Then none of the $S_i$ divides $b$, because the other two are even. So
$c=1$ is below $b$.
\item[2.] Let $c=N/2$. For the first vector this is $30$, with the remainders $10,0,0,0$, and
$w(30)=30-1-3-10-15=1$. So $c$ is below every $b$ with $30\le b\le39$ or $50\le b\le59$. For the second vector it
is $48$, with the remainders $16,0,0,0$, and $w(48)=48-1-6-16-24=1$. So $c$ is below every $b$ with $48\le b\le63$ or $80\le b\le95$.
\item[3.] The numbers $b$ that are left are in Table~\ref{tab:idp}. For each of them either $w(b)=1$, or the table gives a suitable~$c$.
\end{enumerate}

Now let $\simp q$ be any IDP reflexive simplex with multiplicity vector $(1,1,1,1)$ and poset $\Omega$. By \eqref{eq:order} the
number $S_4$ divides $S_1$ and $S_2$, the number $S_2$ divides $S_1$, and there are no other divisibilities between
the $S_i$. We determine $S_4,S_3,S_2,S_1$ one after the other from \eqref{eq:sum} and \eqref{eq:necessary}.

By \eqref{eq:last} we have $S_4=2$. For $j=3$ equation \eqref{eq:necessary} is $S_3-\fl{S_3/2}=2$, so $S_3$ is $3$ or $4$. Since $S_4$ does not divide
$S_3$, we get $S_3=3$.

By \eqref{eq:sum}, $1/S_2<1-1/2-1/3=1/6$, so $S_2\ge7$. For $j=2$ equation \eqref{eq:necessary} is $f(S_2)=2$ with
$f(b)=b-\fl{b/2}-\fl{b/3}$. We have $f(b+6)=f(b)+1$, and $f(1),\dots,f(6)$ are $1,1,1,1,2,1$. So $S_2$ is one of the numbers
$7,8,9,10,12$. It is divisible by $S_4=2$ and not by $S_3=3$. Hence $S_2=8$ or $S_2=10$.

By \eqref{eq:sum}, $1/S_1+1/N=1/6-1/S_2$. This is $1/24$ for $S_2=8$ and $1/15$ for $S_2=10$. Moreover $N/S_1=r_1$ is a positive integer.

If $S_2=8$, then $S_1=8k$ with an integer $k$, and $N/S_1=24/(S_1-24)=3/(k-3)$. So $k$ is $4$ or $6$. Since $3$ does not divide
$S_1$, we get $S_1=32$ and $N=96$. This is $q=(3,12,32,48)$.

If $S_2=10$, then $S_1=10k$, and $N/S_1=15/(S_1-15)=3/(2k-3)$. So $k$ is $2$ or $3$. Since $3$ does not divide $S_1$, we get $S_1=20$
and $N=60$. This is $q=(3,6,20,30)$.

(b) For $d=4$ this is (a). If the statement holds for $d$ and a poset $\Omega'$, then by Proposition~\ref{prop:top}, with
$y=x_{d+1}$, it holds for $d+1$ and the poset $(\Omega')^+$.
\end{proof}

The proof shows how the second simplex arises. When $S_3$ and $S_4$ are fixed, equation \eqref{eq:necessary}
and the divisibility relations leave two values for $S_2$, and both lead to a simplex.

\section{Posets without a simplex}\label{sec:exist}

\begin{proof}[Proof of Theorem~\ref{thm:exist}]
(a) Suppose that $\simp q$ is IDP and reflexive with multiplicity vector $(1,1,1,1,2)$ and poset $A$ or $B$. By \eqref{eq:order} this means the
following for $S_1>S_2>S_3>S_4>S_5$.
\begin{itemize}
\item[$A$:] $S_1$ is divisible by $S_3$ and $S_4$, and $S_2$ is divisible by $S_3$ and $S_5$.
\item[$B$:] $S_1$ is divisible by $S_3$ and $S_5$, and $S_2$ is divisible by $S_3$ and $S_4$.
\end{itemize}
There are no other divisibilities between the $S_i$. As before we use \eqref{eq:necessary} for $j=5,4,3,2$ and then \eqref{eq:sum}. Only four
simplices will be left, and we show that they are not IDP.

\emph{The numbers $S_5$, $S_4$ and $S_3$.} By \eqref{eq:last} we have $S_5=3$. For $j=4$ equation \eqref{eq:necessary} is
$S_4-2\fl{S_4/3}=2$. If $S_4=3k+t$ with $0\le t\le2$, this says $k+t=2$. Since $S_4>3$, we get $S_4=4$ or $S_4=6$. But $S_5=3$ does
not divide $S_4$, so $S_4=4$.

By \eqref{eq:sum}, $1/S_3<1-2/3-1/4=1/12$, so $S_3\ge13$. For $j=3$ equation \eqref{eq:necessary} is $f(S_3)=2$ with
\[
  f(b)=b-2\Bigl\lfloor\frac b3\Bigr\rfloor-\Bigl\lfloor\frac b4\Bigr\rfloor .
\]
We have $f(b+12)=f(b)+1$, and $f(0),f(1),\dots,f(11)$ are $0,1,2,1,1,2,1,2,2,1,2,3$. So the solutions of $f(b)=2$ with $b\ge13$ are
$13$, $15$, $16$, $18$, $21$ and $24$. Neither $3$ nor $4$ divides $S_3$, and only $13$ has this property. So $S_3=13$.

\emph{The number $S_2$.} By \eqref{eq:sum}, $1/S_2<1/12-1/13=1/156$, so $S_2>156$. For $j=2$ equation \eqref{eq:necessary} is $g(S_2)=2$ with
$g(b)=f(b)-\fl{b/13}$.

For the poset $A$ the number $S_2$ is a multiple of $13$ and of $3$, so $S_2=39m$ with $m\ge5$, and $4$ does not divide $m$. We have
\[
  g(39m)=39m-26m-\Bigl\lfloor\frac{39m}4\Bigr\rfloor-3m=m-\Bigl\lfloor\frac{3m}4\Bigr\rfloor=\Bigl\lceil\frac m4\Bigr\rceil .
\]
This is $2$ for $5\le m\le8$. So $m$ is $5$, $6$ or $7$, and $S_2$ is $195$, $234$ or $273$.

For the poset $B$ the number $S_2$ is a multiple of $13$ and of $4$, so $S_2=52m$ with $m\ge4$, and $3$ does not divide $m$. We have
\[
  g(52m)=52m-2\Bigl\lfloor\frac{52m}3\Bigr\rfloor-13m-4m=m-2\Bigl\lfloor\frac m3\Bigr\rfloor .
\]
If $m=3k+t$ with $t\in\{1,2\}$, this is $k+t$. Since $m\ge4$, we have $k\ge1$, so $g(52m)=2$ only for $m=4$, and $S_2=208$.

\emph{The numbers $S_1$ and $N$.} By \eqref{eq:sum}, $1/S_1+1/N=1/156-1/S_2=1/M$ with
\[
  M=780,\ 468,\ 364\quad\text{for }S_2=195,\ 234,\ 273,\qquad\text{and}\qquad M=624\quad\text{for }S_2=208 .
\]
Hence $N/S_1=M/(S_1-M)$, and this is the positive integer $r_1$.

For the poset $A$ the number $S_1$ is a multiple of $13$ and of $4$, so $S_1=52k$, and $3$ does not divide $k$.
\begin{itemize}
\item If $S_2=195$, then $r_1=15/(k-15)$, so $k\in\{16,18,20,30\}$. Since $3$ does not divide $k$, we get $S_1=832$ and $N=15\cdot832=12480$, or
$S_1=1040$ and $N=3\cdot1040=3120$. The second case is impossible by \eqref{eq:necessary} for $j=1$, because
\[
  1040-2\cdot346-260-80-5=3\ne2 .
\]
\item If $S_2=234$, then $r_1=9/(k-9)$, so $k\in\{10,12,18\}$. Only $10$ is not divisible by $3$, and we get $S_1=520$ and $N=9\cdot520=4680$.
\item If $S_2=273$, then $r_1=7/(k-7)$, so $k\in\{8,14\}$, and $N$ is $7\cdot416=2912$ or $1\cdot728=728$. Neither is divisible by $S_5=3$, so this case is
impossible.
\end{itemize}

For the poset $B$ the number $S_1$ is a multiple of $13$ and of $3$, so $S_1=39k$, and $4$ does not divide $k$. We have $r_1=16/(k-16)$, so
$k\in\{17,18,20,24,32\}$. Since $4$ does not divide $k$, we get $S_1=663$ and $N=16\cdot663=10608$, or $S_1=702$ and
$N=8\cdot702=5616$.

\begin{table}[ht]
\centering
\begin{tabular}{clrlrl}
\toprule
poset & $(S_1,S_2,S_3,S_4,S_5)$ & $N$ & $(r_1,r_2,r_3,r_4,r_5)$ & $b$ & remainders of $b$\\
\midrule
$A$ & $(832,195,13,4,3)$ & 12480 & $(15,64,960,3120,4160)$ & 5852 & 28, 2, 2, 0, 2\\
$A$ & $(520,234,13,4,3)$ & 4680 & $(9,20,360,1170,1560)$ & 236 & 236, 2, 2, 0, 2\\
$B$ & $(663,208,13,4,3)$ & 10608 & $(16,51,816,2652,3536)$ & 3980 & 2, 28, 2, 0, 2\\
$B$ & $(702,208,13,4,3)$ & 5616 & $(8,27,432,1404,1872)$ & 704 & 2, 80, 2, 0, 2\\
\bottomrule
\end{tabular}
\caption{The four simplices that are left, with multiplicity vector $(1,1,1,1,2)$, and for each of them a number $b$ with $w(b)=2$
that has only $0$ and $b$ below it.}
\label{tab:none}
\end{table}

\emph{The four simplices are not IDP.} They are listed in Table~\ref{tab:none}, together with a number $b$ and its remainders modulo
$S_1,\dots,S_5$. We have
\begin{align*}
  w(5852)&=5852-7-30-450-1463-2\cdot1950=2,\\
  w(236)&=236-0-1-18-59-2\cdot78=2,\\
  w(3980)&=3980-6-19-306-995-2\cdot1326=2,\\
  w(704)&=704-1-3-54-176-2\cdot234=2 .
\end{align*}
We show that in each case $c\below b$ holds only for $c=0$ and $c=b$. Since $w(0)=0$ and $w(b)=2$, Lemma~\ref{lem:points}(a) then says that the
simplex is not IDP. Let $c\below b$. In all four cases $b$ is a multiple of $4$, and so $c$ is a multiple of $4$.
\begin{itemize}
\item $N=12480$, $b=5852=7\cdot832+28$. Here $c=832a+4u$ with $0\le a\le7$ and $0\le u\le7$. The remainder of $832a$ modulo $195$ is
$0$, $52$, $104$, $156$, $13$, $65$, $117$, $169$ for $a=0,1,\dots,7$. The remainder of $c$ modulo $195$ has to be at most $2$, and $4u\le28$. This is possible only
for $a=0$, $u=0$ and for $a=7$, $u=7$, because $169+28=195+2$. So $c=0$ or $c=5852$.
\item $N=4680$, $b=236=234+2$. The remainder of $c$ modulo $234$ is at most $2$, and $c\le236$. The multiples of $4$ among
$0,1,2,234,235,236$ are $0$ and $236$.
\item $N=10608$, $b=3980=6\cdot663+2$. Here $c=663a+t$ with $0\le a\le6$ and $0\le t\le2$. Since $663a\equiv-a$ modulo $4$, we have $t\equiv a$ modulo
$4$. So $c$ is one of the numbers $0$, $664$, $1328$, $2652$, $3316$, $3980$. Their remainders modulo $208$ are $0$, $40$, $80$, $156$, $196$, $28$, and the remainder
has to be at most $28$. So $c=0$ or $c=3980$.
\item $N=5616$, $b=704=702+2$. The remainder of $c$ modulo $702$ is at most $2$, and $c\le704$. The multiples of $4$ among
$0,1,2,702,703,704$ are $0$ and $704$.
\end{itemize}
This contradicts the assumption that $\simp q$ is IDP, and (a) is proved.

(b) For $d=5$ this is (a). If the statement holds for $d$ and a poset $\Omega'$, then by Proposition~\ref{prop:top}, with
$y=x_{d+1}$, it holds for $d+1$ and the poset $(\Omega')^+$.
\end{proof}

In terms of lattice points the last case means the following. For $q=(8,27,432,\allowbreak1404,\allowbreak1872,\allowbreak1872)$ the point
$z=(-1,-3,-54,\allowbreak-176,\allowbreak-234,\allowbreak-234)$ is a lattice point of $2\simp q$, but it is not a sum of two lattice points of $\simp q$.

\section{What is left of the conjecture}\label{sec:left}

There are $40$ naturally labeled posets on $\{1,2,3,4\}$ and $357$ on $\{1,2,3,4,5\}$ \cite{OEIS}. For given $x$ the equation
\eqref{eq:sum} has only finitely many solutions, because it bounds $S_i$ from both sides when $S_{i+1},\dots,S_d$ are chosen. A program
can list the solutions in which all $S_i$ divide $N$ and \eqref{eq:necessary} holds, and it can test with Lemma~\ref{lem:points}(a) which of
them are IDP. The numbers in this section were found in this way.

For $x=(1,1,1,1)$ there are $52$ reflexive simplices, and $45$ of them are IDP. For $37$ of the $40$ posets there is exactly one
IDP reflexive simplex. The other three posets are shown in Table~\ref{tab:several}. The last of them, with its three simplices,
is the example of \cite{For}. For $x=(1,1,1,1,1)$ there are $524$ IDP reflexive
simplices. Here $276$ of the $357$ posets belong to exactly one of them, and the other $81$ posets to two or more. The largest number
is seven, for the poset with the relations $1<4$, $1<5$, $2<5$ and $3<5$.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
relations & vectors $q$\\
\midrule
$1<4$, $2<4$ & $(6,21,56,84)$, $(12,39,104,156)$, $(15,24,80,120)$\\
$1<2$, $1<4$, $2<4$ & $(3,6,20,30)$, $(3,12,32,48)$\\
$1<3$, $1<4$, $2<4$ & $(2,9,24,36)$, $(4,15,40,60)$, $(5,9,30,45)$\\
\bottomrule
\end{tabular}
\caption{The posets on $\{1,2,3,4\}$ that belong to more than one IDP reflexive simplex with multiplicity vector $(1,1,1,1)$.}
\label{tab:several}
\end{table}

In our computations uniqueness fails less often for larger multiplicities. By Theorem~\ref{thm:unique}(b) it does not suffice that
$x_d\ge2$. But the data leave room for the following.

\begin{question}\label{q:unique}
Let $x_i\ge2$ for all $i\ge4$. Is there at most one IDP reflexive simplex $\simp q$ with multiplicity vector $x$ and poset $\Omega$ for every
naturally labeled poset $\Omega$ on $\{1,\dots,d\}$?
\end{question}

For $d\le3$ the answer is yes by the results quoted in the introduction. A computation shows that it is also yes in the
following two ranges.
\begin{itemize}
\item $d=4$ and $x_i\le4$ for all $i$. These are $192$ vectors $x$ with $x_4\ge2$.
\item $d=5$ and $x_i\le3$ for all $i$. These are $108$ vectors $x$ with $x_4\ge2$ and $x_5\ge2$.
\end{itemize}
Many of the simplices in these ranges are so large that we did not decide whether they are IDP. But whenever two or more
solutions of \eqref{eq:sum} and \eqref{eq:necessary} have the same poset, the program finds for all of them, except at most
one, a number $b$ with $w(b)\ge2$ that has no $c$ with $w(c)=1$ below it. For small $N$ it goes through all $b$. For large $N$ it
tries the numbers $b=aS_i+t$ with $0\le t<S_i$ and with small $a$ and $t$. For such a $b$ only few $c$ have to be looked at,
because $c\below b$ implies $c=a'S_i+t'$ with $0\le a'\le a$ and $0\le t'\le t$. So these results do not depend on a bound for $N$.

The condition in the question is not necessary. For $d=4$ and $x_i\le4$ uniqueness fails exactly for the $28$ vectors $x$ with
$x_4=1$ and $\min(x_1,x_2)=1$. For the vectors $(a,1,1,1)$ it fails for every $a\ge1$ by \cite{For}. For the other vectors with
$x_4=1$, for example for $(2,2,1,1)$, every poset belongs to at most one IDP reflexive simplex.

For $d=4$ we found no failure of existence. If $x_i\le3$ for all $i$, every one of the $40$ posets belongs to at least one IDP
reflexive simplex. In this range all solutions were decided. The numbers $N$ go up to about $2\cdot10^8$.

\begin{question}\label{q:exist}
Let $d=4$. Is there an IDP reflexive simplex $\simp q$ for every multiplicity vector and every naturally labeled poset on
$\{1,2,3,4\}$?
\end{question}

For $d=5$ and $x_i\le3$ the posets $A$ and $B$ of Theorem~\ref{thm:exist} show a simple pattern. Each of them belongs to exactly one IDP
reflexive simplex if $x_5=1$, and to none if $x_5\ge2$. We do not know whether this is so for all $x$.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, and run for less than
a minute each. All tests use exact arithmetic.

The program \file{verify.py} works with the definitions. It finds the facets of a simplex by solving linear equations. For the
two simplices $P$ of Theorem~\ref{thm:unique}(a) it lists all lattice points of $P$, $2P$, $3P$ and $4P$ and tests that each of them is a sum
of lattice points of $P$. This is enough, because for $k\ge5$ every lattice point of $kP$ is the sum of a vertex of $P$ and of a
lattice point of $(k-1)P$. For larger simplices it generates all lattice points of the set $\Pi$ in the proof of
Lemma~\ref{lem:points} and tests these. It lists all reflexive simplices with multiplicity vector $(1,1,1,1,2)$ and poset $A$ or
$B$, without the condition \eqref{eq:necessary}. There are $13$ with poset $A$ and $7$ with poset $B$, and none of them is IDP. It also
checks what was said about $d=1$ and $d=2$ for $x_i\le3$, about $d=3$ for $x_i\le2$, and about $x=(1,1,1,1)$.

The program \file{second\_check.py} shares no code with the first one. It checks Table~\ref{tab:idp}, every step of the proofs in
Sections~\ref{sec:unique} and~\ref{sec:exist}, Proposition~\ref{prop:top} in several hundred examples, Table~\ref{tab:several} with another way
to list the reflexive simplices, and the seven families in \cite[Theorem 9]{BDHLS} for $x_i\le3$.

The other numbers in Section~\ref{sec:left} were found with a third program, \file{search.c}. Its results are in the file
\file{search\_results.txt}.

No computation is used in the proofs of the theorems.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}